\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\PassOptionsToPackage{hyphens}{url}\usepackage{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}[1]{e^{#1}}

\newcommand{\gen}[1]{\langle #1\rangle}

\title[Hadamard difference sets with Sylow 3-subgroup $C_9$]{Four Hadamard difference sets in groups of
order $36864$ with cyclic Sylow $3$-subgroup $C_9$}
\author{A. J. Johnson}
\date{Version 1.3, 24 December 2026. Not peer reviewed. Machine-written: no human has checked the
mathematics or the programs.}

\begin{document}
\sloppy

\begin{abstract}
We give $(36864,18336,9120)$ Hadamard difference sets in the four abelian groups $C_9\times H$ with
$H=C_{16}^2\times C_2^4$, $C_{16}\times C_8\times C_2^5$, $C_{16}^2\times C_4\times C_2^2$ and
$C_{16}\times C_8\times C_4\times C_2^3$, each $H$ of order $2^{12}$. Question 6.8 of Feng, Leung,
Schmidt and Smith (2014) asks whether some $C_9\times H$, with $H$ an abelian group of order
$2^{2a}$ and $a\ge4$, contains such a set. Gu and FireflySentinel answered it in December 2026 with
an example at $a=7$; the last version of Gu's record that we read lists $a=4,5,6$ as open. The sets here have $a=6$.
The construction assigns to each character of an elementary abelian subgroup one packet of nine signed
cosets, of one of two shapes, or a combination of four such packets, and tiles the group with them. We prove that it gives
difference sets, and the four stored sets were also checked by exact counts of all differences with
separately written programs. This paper does not treat $a=4$ or $a=5$. Version 2.8 of a record of the same project
(Zenodo, 10.5281/zenodo.25531605, 22 December 2026) lists sets for two groups with $a=5$, found by a further
construction that is not part of this paper; for $a=4$ we know of no set. The construction, the
programs and the text were produced by AI systems. No person has checked the mathematics.
\end{abstract}

\maketitle

\noindent\textit{Status.} Machine-written. No human has read the proofs or the programs. The stored
sets rest on exact integer counts (Section~\ref{sec:checks}) that do not use the proofs.
Section~\ref{sec:not} says what is not shown, and Section~\ref{sec:ai} who produced what.

\section{Introduction}\label{sec:intro}

A $(v,k,\lambda)$ difference set in a finite abelian group $G$ of order $v$ is a $k$-subset $D$ such
that every nonzero $g\in G$ has exactly $\lambda$ representations $g=d-d'$ with $d,d'\in D$. It is a
\emph{Hadamard} (or Menon) difference set if $(v,k,\lambda)=(4u^2,2u^2-u,u^2-u)$ for an integer
$u\ge1$; see Menon~\cite{Menon1962} and Turyn~\cite{Turyn1965}.

Lander~\cite{Lander1983} conjectured that if a prime $p$ divides both $v$ and $k-\lambda$, then the
Sylow $p$-subgroup of an abelian group with a $(v,k,\lambda)$ difference set is not cyclic. Feng,
Leung, Schmidt and Smith~\cite{FLSS2014} studied this for Hadamard difference sets. Their Question
6.8 asks whether, for some $a\ge4$ and some abelian group $H$ of order $2^{2a}$, the group
$C_9\times H$ contains a Hadamard difference set. In December 2026 Gu~\cite{Gu2026}, with
FireflySentinel~\cite{Firefly2026}, gave such a set in $C_9\times C_8^3\times C_2^5$, so $a=7$, and
by products with groups of order $4$ further ones for every larger $a$. The last version of the
record that we read asks whether $a=4$, $5$ or $6$ can occur. This paper gives examples with $a=6$.
Sets for two groups with $a=5$ are listed in version 2.8 of a record of the same project~\cite{Rec28}; they use an
additional packet shape and are not treated here.

\begin{theorem}\label{thm:main}
Each of the following groups $C_9\times H$ contains a $(36864,18336,9120)$ difference set.
\begin{center}
\begin{tabular}{lll}
\toprule
$H$ & invariant factors of $C_9\times H$ & proof \\
\midrule
$C_{16}^2\times C_2^4$ & $[2,2,2,2,16,144]$ & Theorem~\ref{thm:square}\\
$C_{16}\times C_8\times C_2^5$ & $[2,2,2,2,2,8,144]$ & Theorem~\ref{thm:square}\\
$C_{16}^2\times C_4\times C_2^2$ & $[2,2,4,16,144]$ & Theorem~\ref{thm:paired}\\
$C_{16}\times C_8\times C_4\times C_2^3$ & $[2,2,2,4,8,144]$ & Theorem~\ref{thm:paired}\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

Here $u=96$, the order $k-\lambda=9216=96^2$ is divisible by $3$, and the Sylow $3$-subgroup $C_9$ is
cyclic. So these are further counterexamples to Lander's conjecture, after Gu's. Known extension
steps, proved in Proposition~\ref{prop:ext}, carry them to larger groups.

\begin{corollary}\label{cor:prod}
Let $G_0$ be one of the groups of Theorem~\ref{thm:main}, and let $G_0,G_1,\dots,G_m$ be abelian groups such that, for each
$i$, $G_{i+1}$ has a subgroup of index $2$ isomorphic to $G_i\times C_2$. Then every $G_i$ contains a Hadamard difference set. This
includes $G_0\times K$ for every direct product $K$ of groups of order $4$. In particular, for every $a\ge6$ there is an abelian
group $H'$ of order $2^{2a}$ such that $C_9\times H'$ contains a Hadamard difference set.
\end{corollary}

For $a\ge7$ the last statement is already in Gu's record~\cite{Gu2026}. With one or two steps the corollary reaches, by the count
of a separate lane, $34$ groups ($11$ of order $147456$ and $23$ of order $589824$) that are open in Gordon's table~\cite{GordonTable}, at commit 83606cd (15 December 2026) and still at commit 38b9994 (22 December 2026); $C_9\times C_{32}\times C_{16}\times C_2^5$ is one. That lane built the $34$ sets.
They are listed in version 2.8 of the project's record~\cite{Rec28}, after a second check at all shifts by a program of an OpenAI lane
and a bounded search that located no earlier source. The list is not part of this paper.
The four groups of Theorem~\ref{thm:main} are also open in Gordon's table at both commits.
Version 2.9 of the record~\cite{Rec29} (23 December 2026) lists sets in $37$ further groups $C_9\times H$, $H$ a $2$-group, with Hadamard
parameters, $14$ of order $147456$ and $23$ of order $589824$, all distinct from the $34$. Each was obtained from a set of version 2.8 by a theorem of Davis and
Jedwab~\cite{DavisJedwab1997} or by a product. Version 3.0~\cite{Rec30} (24 December 2026) adds no group of this form.

The method starts from the one in~\cite{Gu2026}: prescribe the Fourier transform of the sign
function $1-2\cdot1_D$ through signed characters on the cosets of an elementary abelian subgroup $A$
of $H$. The use of signed characters of an elementary abelian group on its cosets is older. It is a classical ingredient of McFarland's
hyperplane construction~\cite{McFarland1973} (1973), in the form with characters that Applebaum et al.~\cite[Theorem~1.8]{ApplebaumEtAl2023}
give with a proof credited to Dillon; Section~2 of that paper also relates its signature sets to the covering extended building sets of Davis and
Jedwab~\cite{DavisJedwab1997}. The packet shapes and their assignments used here are those described below, building on Gu's method.
In Gu's set $|A|=2^8$ and $|H/A|=2^6$. By the decomposition of that set in our lane records,
each cell (coset of $A$) carries either one character with coefficient $\pm2$ or four with
coefficient $\pm1$, in the normalization $2(1-2\cdot1_D)$, and the packets have three shapes. Here
each cell carries exactly one signed character and there are two shapes of nine cells each; the second
consists of six cells and three cells that can be placed independently. For the first two groups
$|A|=2^6$, $H/A\cong C_8\times C_8$ and each character of $A$ has one packet. For the last two $|A|=2^5$,
$H/A\cong C_8^2\times C_2$ and each character of $A$ has four packets.

\section{Signed cosets and a criterion}\label{sec:crit}

Let $G$ be a finite abelian group, written additively, and let $A\le G$ be a nontrivial elementary
abelian $2$-subgroup. Write $\ee{g}$ for the element $g$ in the group ring $\Z[G]$, so
$\ee{g}\ee{h}=\ee{g+h}$, and extend characters of $G$ linearly to $\Z[G]$. The transform of a function
$f:G\to\Z$ is $\hat f(\chi)=\sum_{x\in G}f(x)\chi(x)$. Characters of $A$ take values $\pm1$; we call
them \emph{labels}. Cosets of $A$ in $G$ are called \emph{cells}.

For a label $\mu$, an element $g\in G$ and a sign $s$, the \emph{pulse} $(g,\mu,s)$ is the function
on $G$ that takes the value $s\mu(\alpha)$ at $g+\alpha$ for $\alpha\in A$ and is $0$ outside $g+A$.
Its transform is
\begin{equation}\label{eq:pulse}
s\,\chi(g)\sum_{\alpha\in A}\mu(\alpha)\chi(\alpha)=
\begin{cases}|A|\,s\,\chi(g)&\text{if }\chi|_A=\mu,\\0&\text{otherwise,}\end{cases}
\end{equation}
because $\mu$ is real. We say that $\chi$ \emph{extends} $\mu$ if $\chi|_A=\mu$. For
$X=\sum_i s_i\ee{g_i}\in\Z[G]$ with $s_i=\pm1$, let $X[\mu]$ be the sum of the pulses
$(g_i,\mu,s_i)$. By~\eqref{eq:pulse} its transform is $|A|\chi(X)$ at the characters that extend
$\mu$, and $0$ at all others.

\begin{lemma}\label{lem:crit}
Suppose that for each label $\mu$ there is an $X_\mu=\sum_i s_{\mu,i}\ee{g_{\mu,i}}$ with signs
$s_{\mu,i}=\pm1$ such that
\begin{enumerate}
\item every cell of $G$ contains exactly one of the elements $g_{\mu,i}$, over all $\mu$ and $i$;
\item there is a constant $c>0$ with $|\chi(X_\mu)|=c$ for all $\mu$ and all $\chi$ that extend $\mu$;
\item the trivial character takes the value $+c$ on $X_1$, where $1$ is the trivial label.
\end{enumerate}
Then $|G|=(c|A|)^2$, and $D=\{x\in G:f(x)=-1\}$, with $f=\sum_\mu X_\mu[\mu]$, is a Hadamard difference
set with $u=c|A|/2$.
\end{lemma}

\begin{proof}
By (1) the function $f$ takes only the values $\pm1$. Each character $\chi$ of $G$ extends exactly one
label $\mu$, so $\hat f(\chi)=|A|\chi(X_\mu)$ and $|\hat f(\chi)|=c|A|$ by (2). Fourier inversion gives
\[
\sum_{x\in G}f(x)f(x+g)=\frac1{|G|}\sum_\chi|\hat f(\chi)|^2\,\overline{\chi(g)}
=\begin{cases}(c|A|)^2&g=0,\\0&g\ne0.\end{cases}
\]
At $g=0$ the left side is $|G|$, so $|G|=(c|A|)^2$. By (3) the sum of $f$ is $|G|-2|D|=c|A|$, so $c|A|$ is an
integer, and it is even because $|G|$ is even. Put $u=c|A|/2$. Then $|G|=4u^2$ and
$|D|=(4u^2-2u)/2=2u^2-u$. With $f=1-2\cdot1_D$, for $g\ne0$,
\[
0=\sum_xf(x)f(x+g)=|G|-4|D|+4\,\#\{x:x\in D,\ x+g\in D\},
\]
so the number of representations of $g$ is $|D|-u^2=u^2-u$.
\end{proof}

The next statement is a case of a theorem of Davis and Jedwab \cite[Theorem 2.4]{DavisJedwab1997} on covering extended building
sets, as cited in our notes; we did not read that paper directly, and the short proof given here is self-contained.

\begin{proposition}\label{prop:ext}
Let $G_0$ be an abelian group with a Hadamard difference set with parameter $u$, and let $G$ be an abelian group with a
subgroup $L=G_0\times\gen{\tau}$ of index $2$, where $\tau$ has order $2$. Then $G$ contains a Hadamard difference set with parameter $2u$.
\end{proposition}

\begin{proof}
Let $f$ be the sign function of the given set; by its autocorrelation $|\hat f|=2u$ everywhere, and its sum is $2u$. Fix $g\in
G\setminus L$. For $x\in G_0$ and $j\in\{0,1\}$ put $F(x+j\tau)=f(x)$ and $F(g+x+j\tau)=(-1)^jf(x)$. This defines $F:G\to\{\pm1\}$. Let $\chi$
be a character of $G$ and $\chi_0$ its restriction to $G_0$. If $\chi(\tau)=1$, the coset $L$ contributes $2\hat f(\chi_0)$ to $\hat
F(\chi)$ and $g+L$ contributes $0$. If $\chi(\tau)=-1$, then $L$ contributes $0$ and $g+L$ contributes $2\chi(g)\hat f(\chi_0)$. So
$|\hat F|=4u$ everywhere, and the sum of $F$ is $4u$. The computation in the proof of Lemma~\ref{lem:crit} now applies with
$c|A|$ replaced by $4u$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:prod}]
Apply Proposition~\ref{prop:ext} at each step. A group $K_0$ of order $4$ contains a subgroup $C_2$ of index $2$, so $G_0\times K_0$ is
reached from $G_0$ in one step. The groups $C_9\times H\times K$ with $|K|=4^m$ have $2$-part of order $2^{12+2m}$.
\end{proof}

\section{Two packets of nine pulses}\label{sec:packets}

From now on $G=C_9\times H$ with $C_9=\Z/9$, and $A\le H$. Let $w=(3,0)\in G$, an element of order $3$.
Let $z\in H$ satisfy $8z\in A$. Define in $\Z[G]$
\begin{align*}
V_z&=-\ee{4z}+(1-\ee{4z})(\ee{z}+\ee{3z})+(\ee{w}+\ee{2w})(1+\ee{4z}),\\
T_z&=(\ee{w}-\ee{2w})(1+\ee{2z}+\ee{6z}),\qquad\qquad
K=1+\ee{w}+\ee{2w}.
\end{align*}
Written out, $V_z$ has nine terms with coefficients $\pm1$: $\ee{z}$, $\ee{3z}$, $-\ee{5z}$,
$-\ee{7z}$, $-\ee{4z}$, and $\ee{jw}$, $\ee{jw+4z}$ for $j=1,2$. We call $T_z$, with six terms, a
\emph{tail}, and $K$, with three terms, a \emph{head}.

\begin{lemma}\label{lem:V}
If $\mu(8z)=1$ and $\chi$ extends $\mu$, then $|\chi(V_z)|=3$. If $\chi$ is trivial, $\chi(V_z)=3$.
\end{lemma}

\begin{proof}
Let $\zeta=\chi(z)$, $\beta=\zeta^4$ and $\omega=\chi(w)$, so $\omega^3=1$. Since $\beta^2=\mu(8z)=1$,
we have $\beta=\pm1$. If $\beta=1$, then $\chi(V_z)=-1+2(\omega+\omega^2)$, which is $3$ for $\omega=1$
and $-3$ otherwise. If $\beta=-1$, then $\chi(V_z)=1+2(\zeta+\zeta^3)$. Here $\zeta^4=-1$, so
$(\zeta+\zeta^3)^2=\zeta^2(1+\zeta^4)+2\zeta^4=-2$. Thus $\zeta+\zeta^3=\pm\sqrt{-2}$ and
$|\chi(V_z)|^2=1+4\cdot2=9$.
\end{proof}

\begin{lemma}\label{lem:P}
Suppose $\mu(8z)=-1$ and $\chi$ extends $\mu$. If $\chi(w)\ne1$, then $|\chi(T_z)|=3$ and $\chi(K)=0$.
If $\chi(w)=1$, then $\chi(T_z)=0$ and $\chi(K)=3$. Hence $|\chi(\pm\ee{g}T_z\pm\ee{h}K)|=3$ for all
$g,h\in G$ and all signs.
\end{lemma}

\begin{proof}
Let $\omega=\chi(w)$ and $\eta=\chi(2z)$, so $\eta^4=-1$. As in Lemma~\ref{lem:V},
$\eta+\eta^3=\pm\sqrt{-2}$, so $|1+\eta+\eta^3|^2=3$. If $\omega\neq1$, then
$|\omega-\omega^2|^2=|1-\omega|^2=3$ and $1+\omega+\omega^2=0$. If $\omega=1$, the two values are $0$
and $3$.
\end{proof}

Tails and heads of the same label are thus supported on complementary sets of characters, so
a head may be placed anywhere, independently of its tail.

\section{The layout on nine copies of an 8 by 8 square}\label{sec:layout}

Let $S=\Z/9\times(\Z/8)^2$, a set of $576$ points, with unit vectors $e_0,e_1$ of $(\Z/8)^2$. The first
coordinate is the \emph{layer}. For $t\in\{0,1,2\}$, $p\in(\Z/8)^2$ and an axis $k\in\{0,1\}$ the
packets of Section~\ref{sec:packets} occupy these points:
\begin{itemize}
\item $V(t,p,k)$: the points $(t,p+he_k)$ for $h=1,3,4,5,7$, and $(t+3,p+he_k)$, $(t+6,p+he_k)$ for
$h=0,4$;
\item $T(t,p,k)$: the points $(t+3,p+he_k)$ and $(t+6,p+he_k)$ for $h=0,2,6$;
\item $K(t,p)$: the \emph{column} $(t,p),(t+3,p),(t+6,p)$.
\end{itemize}

\begin{proposition}\label{prop:layout}
$S$ is the disjoint union of $32$ sets $V(t,p,k)$, $32$ sets $T(t,p,k)$ and $32$ sets $K(t,p)$, with
$16$ of the $V$ and $16$ of the $T$ on each axis $k$.
\end{proposition}

\begin{proof}
Put $c_0=(0,0)$, $c_1=(1,0)$, $c_2=(1,1)$, $c_3=(0,1)$, with indices modulo $4$, and let $Q_i$ be the
set of $p\in(\Z/8)^2$ with $p\equiv c_i\pmod2$. For $Q_i$ let $j\equiv i\pmod2$, $j\in\{0,1\}$, be the \emph{first
axis} and $1-j$ the \emph{second axis}. Then $c_{i+1}\equiv c_i+e_j\pmod2$, and the first axis of
$Q_{i+1}$ is the second axis of $Q_i$. For $a,b\in\Z/4$ let $[a,b]_i$ be the point of $Q_i$ whose
coordinate is $c_i(j)+2a$ on the first axis and $c_i(1-j)+2b$ on the second. For each $i$ take the following
packets, with ``first'' and ``second'' naming the axis $k$.
\begin{itemize}
\item For $t=0$ and $t=1$: $V$ on the first axis at $[0,-1]_i$, $[0,0]_i$, $[0,1]_i$; $T$ on the first
axis at $[0,2]_i$; $T$ on the second axis at $[-1,0]_i$ and $[1,0]_i$.
\item For $t=2$: $V$ on the first axis at $[0,0]_i$ and $[1,1]_i$; $T$ on the second axis at $[0,2]_i$ and
$[1,3]_i$.
\end{itemize}

Fix $t$ and call the layers $t$, $t+3$, $t+6$ the lower layer and the two upper layers. A packet $V$ at $[a,b]_i$ on
the first axis occupies
\begin{itemize}
\item in $Q_i$: the point $[a,b]_i$ in both upper layers and the point $[a+2,b]_i$ in all three layers;
\item in $Q_{i+1}$: in the lower layer, the four points $[b,b']_{i+1}$ with $b'\in\Z/4$. Indeed these points
$p+he_j$, $h$ odd, run through all four values on the axis $j$, the second axis of $Q_{i+1}$, and
have on the first axis $1-j$ of $Q_{i+1}$ the coordinate $c_i(1-j)+2b=c_{i+1}(1-j)+2b$.
\end{itemize}
So the packets $V$ of $Q_{i-1}$ fill, in the lower layer of $Q_i$, the lines $a=-1,0,1$ when $t\in\{0,1\}$ and
the lines $a=0,1$ when $t=2$, each once. All other occupied points of $Q_i$ come from packets placed at $Q_i$. In
the upper layers they are given by Table~\ref{tab:fill}, where each entry is one packet and no entry is
doubly filled. In the lower layer the packets of $Q_i$ add exactly the points marked $V^*$, which lie
off the lines just listed.

\begin{table}[ht]
\centering
\begin{tabular}{c|cccc}
$t=0,1$&$b=-1$&$b=0$&$b=1$&$b=2$\\\hline
$a=-1$&$T_-$&$T_-$&$T_-$&$T_0$\\
$a=0$&$V$&$V$&$V$&$T_0$\\
$a=1$&$T_+$&$T_+$&$T_+$&$T_0$\\
$a=2$&$V^*$&$V^*$&$V^*$&\text{empty}
\end{tabular}\qquad\quad
\begin{tabular}{c|cccc}
$t=2$&$b=0$&$b=1$&$b=2$&$b=3$\\\hline
$a=0$&$V$&$T_0$&$T_0$&$T_0$\\
$a=1$&$T_1$&$V$&$T_1$&$T_1$\\
$a=2$&$V^*$&\text{empty}&\text{empty}&\text{empty}\\
$a=3$&\text{empty}&$V^*$&\text{empty}&\text{empty}
\end{tabular}
\smallskip
\caption{Occupation of $[a,b]_i$ in the layers $t+3$ and $t+6$. A packet $V$ also occupies the entry
$V^*$ two rows below its own (rows modulo $4$), there in all three layers. Left: $T_0$ is the tail at $[0,2]_i$, on the first axis,
and $T_\pm$ the tails at $[\pm1,0]_i$, on the second axis. Right: $T_0$ and $T_1$ are the tails at
$[0,2]_i$ and $[1,3]_i$, on the second axis.}
\label{tab:fill}
\end{table}

Hence for $t\in\{0,1\}$ every point of $Q_i$ is covered once in all three layers, except the column at
$[2,2]_i$, which is empty. For $t=2$ the same holds except for six empty columns, at $[2,1]_i$, $[2,2]_i$, $[2,3]_i$,
$[3,0]_i$, $[3,2]_i$, $[3,3]_i$. That makes $2\cdot4+4\cdot6=32$ empty columns, which we fill with $32$
sets $K(t,p)$.

There are $2\cdot4\cdot3+4\cdot2=32$ sets $V$ and as many sets $T$. The first axis is $0$ for two of the
classes $Q_i$ and $1$ for the other two. So each axis carries $2\cdot2\cdot3+2\cdot2=16$ sets $V$, and
$2\cdot2\cdot1+2\cdot2\cdot2+2\cdot2=16$ sets $T$.
\end{proof}

\section{The two groups with one square}\label{sec:square}

\begin{theorem}\label{thm:square}
The groups $C_9\times C_{16}^2\times C_2^4$ and $C_9\times C_{16}\times C_8\times C_2^5$ contain
$(36864,18336,9120)$ difference sets.
\end{theorem}

\begin{proof}
In $H=C_{16}^2\times C_2^4$ put $z_0=(1,0;0)$, $z_1=(0,1;0)$ and $A=\gen{8z_0,8z_1}\times C_2^4$. In
$H=C_{16}\times C_8\times C_2^5$ put $z_0=(1,0;0)$, $z_1=(1,1;0)$ and $A=\gen{(8,0)}\times C_2^5$; here
$8z_0=8z_1=(8,0;0)$. In both cases $A$ is elementary abelian of order $2^6$ and $H/A\cong C_8\times C_8$,
with basis the images of $z_0$ and $z_1$. So
\begin{equation}\label{eq:cells}
(t,(p_0,p_1))\mapsto(t,\,p_0z_0+p_1z_1)+A
\end{equation}
is a well defined bijection from $S$ to the cells of $G=C_9\times H$.

Take the layout of Proposition~\ref{prop:layout}. For each of its sets choose integers $p_0,p_1$ that
represent $p$, put $g=(t,p_0z_0+p_1z_1)\in G$, and let the packet be $\ee{g}V_{z_k}$, $\ee{g}T_{z_k}$ or
$\ee{g}K$. By the definitions in Sections~\ref{sec:packets} and~\ref{sec:layout} its terms lie in exactly the
cells of the set, one in each. So the terms of all packets meet every cell exactly once.

It remains to give each of the $64$ labels either one $V$, or one tail and one head, so that the
hypothesis on $\mu(8z_k)$ in Lemma~\ref{lem:V} or~\ref{lem:P} holds. Let
$\eps_k=\mu(8z_k)$.

\emph{First group.} Each pair $(\eps_0,\eps_1)$ belongs to $16$ labels. Give the $16$ packets $V$ on axis $0$ to
$(+,+)$, those on axis $1$ to $(-,+)$, the $16$ tails on axis $0$ to $(-,-)$, and those on axis $1$ to
$(+,-)$.

\emph{Second group.} Here $\eps_0=\eps_1$, and each sign belongs to $32$ labels. Give the $32$ packets $V$ to the
labels with sign $+$ and the $32$ tails to those with sign $-$.

In both cases give the $32$ heads to the $32$ labels that have a tail, in any order. Then
$|\chi(X_\mu)|=3$ for all $\mu$ and all $\chi$ extending $\mu$. The trivial label has a packet
$\ee{g}V_{z_k}$, with value $3$ at the trivial character. Lemma~\ref{lem:crit} applies with $c=3$ and $|A|=64$:
$u=96$, $|G|=192^2=36864$, $|D|=2\cdot96^2-96=18336$ and $\lambda=96^2-96=9120$.
\end{proof}

\section{Two copies of the square and a factor \texorpdfstring{$C_4$}{C4}}\label{sec:paired}

Now $A$ has order $2^5$ and each label needs transform magnitude $c=6$. We group packets in fours.

\begin{lemma}\label{lem:pair}
Let $\mu$ be a label and let $y\in H$ satisfy $2y\in A$ and $\mu(2y)=1$. Let $X,Y\in\Z[G]$ and let $\chi$
extend $\mu$ with $|\chi(X)|=|\chi(Y)|=m$. Then $|\chi(X(1+\ee{y})+Y(1-\ee{y}))|=2m$.
\end{lemma}

\begin{proof}
$\chi(y)^2=\mu(2y)=1$, so $\chi(y)=\pm1$. One of $1+\chi(y)$ and $1-\chi(y)$ is $0$ and the other is $2$.
\end{proof}

\begin{theorem}\label{thm:paired}
The groups $C_9\times C_{16}^2\times C_4\times C_2^2$ and $C_9\times C_{16}\times C_8\times C_4\times
C_2^3$ contain $(36864,18336,9120)$ difference sets.
\end{theorem}

\begin{proof}
Let $z_0,z_1$ be as in the proof of Theorem~\ref{thm:square}, in the factor $C_{16}^2$ or $C_{16}\times
C_8$, let $q$ generate $C_4$, and let $A=\gen{8z_0,8z_1,2q}\times E$, where $E$ is the factor $C_2^2$
or $C_2^3$. Then $A$ is elementary abelian of order $2^5$ and $H/A\cong C_8^2\times C_2$, with basis the images of
$z_0,z_1,q$. The cells of $G$ correspond to $S\times\{0,1\}$, two \emph{copies} of $S$, the
second being the translate of the first by $q$. Use the layout of Proposition~\ref{prop:layout} in both copies.

\emph{Quadruples.} We split the packets $V$, the tails and the heads into quadruples
\begin{equation}\label{eq:quad}
X(1+\ee{y})+Y(1-\ee{y}),
\end{equation}
where $X$ and $Y$ are packets of the same type (both $V$, both tails, or both heads) and, for $V$ and tails,
on the same axis. The translate $\ee yX$ is a packet of the same type and axis. In the cases below the cells
of $X$, $\ee yX$, $Y$ and $\ee yY$ are those of four different sets of the layout. We use two
kinds of quadruples.

\emph{Kind 1}, with $y=q$: take two sets of the layout of the same type and axis, each in both copies.

\emph{Kind 2}: take a \emph{couple}, that is, two sets of the layout with the same $t$ and type (and the same axis, for $V$ and tails) whose
positions differ by $4e_l$ for some axis $l$, and take both of them in both copies. They form a quadruple \eqref{eq:quad} with
$y=4z_l$ (\emph{straight}: $X$ and $Y$ are one set of the couple in copy $0$ and in copy $1$) and also with
$y=4z_l+q$ (\emph{crossed}, with the same $X$ and $Y$). In the crossed form $\ee yX$ lies on the other set of the
couple in copy $1$, and $\ee yY$ on that set in copy $0$, since $2q\in A$.

In the notation of the proof of Proposition~\ref{prop:layout} the following pairs are couples, for each $i$. The axis $l$ is the
second axis of $Q_i$ for $V$ and heads, and the first axis for tails.
\begin{itemize}
\item $V$ at $[0,-1]_i$ and $[0,1]_i$ for $t=0,1$. This gives $4$ couples of $V$ on each axis.
\item Tails at $[-1,0]_i$ and $[1,0]_i$ for $t=0,1$. This gives $4$ couples of tails on each axis.
\item Heads at $[2,1]_i$ and $[2,3]_i$, and at $[3,0]_i$ and $[3,2]_i$, for $t=2$. This gives $8$ couples of heads.
\end{itemize}
The sets of the layout not in these couples are $8$ sets $V$ on each axis, $8$ tails on each axis, and
$16$ heads. Group them in twos, for $V$ and tails within each axis, and use Kind 1. In total this gives, from each kind, $4$ quadruples of $V$
on each axis, $4$ quadruples of tails on each axis, and $8$ quadruples of heads.

\emph{Labels.} Let $\delta=\mu(2q)$ and $\eps_k=\mu(8z_k)$. Give the quadruples of Kind 1 to the $16$ labels with
$\delta=1$ and those of Kind 2 to the $16$ labels with $\delta=-1$. The hypothesis of
Lemma~\ref{lem:pair} then holds for a suitable $y$ in all cases. For Kind 1, $\mu(2y)=\delta=1$. For Kind 2, $\mu(2y)$ is
$\eps_l$ if straight and $\eps_l\delta=-\eps_l$ if crossed, so we take the straight form if
$\eps_l=1$ and the crossed form if $\eps_l=-1$.

The remaining condition for $V$ and tails is on the axes (heads are placed at the end): a label with a quadruple of $V$ on axis $k$ needs
$\eps_k=1$, and one with a quadruple of tails on axis $k$ needs $\eps_k=-1$. For each value of $\delta$ we have to
serve $16$ labels with $4$ quadruples of $V$ and $4$ of tails on each axis.

In $C_{16}^2\times C_4\times C_2^2$ each pair $(\eps_0,\eps_1)$ belongs to $4$ of the $16$ labels. Use:
\begin{center}
\begin{tabular}{cl}
\toprule
$(\eps_0,\eps_1)$ & quadruples for the $4$ labels\\
\midrule
$(+,+)$ & two of $V$ on axis $0$, two of $V$ on axis $1$\\
$(+,-)$ & two of $V$ on axis $0$, two of tails on axis $1$\\
$(-,+)$ & two of $V$ on axis $1$, two of tails on axis $0$\\
$(-,-)$ & two of tails on axis $0$, two of tails on axis $1$\\
\bottomrule
\end{tabular}
\end{center}
In $C_{16}\times C_8\times C_4\times C_2^3$ we have $\eps_0=\eps_1$, and each sign belongs to $8$ of the $16$
labels. The $8$ labels with sign $+$ get the quadruples of $V$ and the others get the quadruples of tails.

In both cases give one quadruple of heads, of the same kind, to each label that has a quadruple of tails; there are $8$ of each for each value of
$\delta$. For labels with $V$, Lemmas~\ref{lem:V} and~\ref{lem:pair} give magnitude $6$ at every $\chi$ extending
$\mu$. For the others, Lemma~\ref{lem:P} gives $m=3$ for both tails and $m=0$ for both heads if $\chi(w)\ne1$, and
the reverse if $\chi(w)=1$, so by Lemma~\ref{lem:pair} the sum of the two quadruples has magnitude $6$. (The elements
$y$ of the two quadruples may differ.) Every cell is used once. The trivial label has $\eps_0=\eps_1=1$ and thus a quadruple
of $V$, with value $3\cdot2+3\cdot0=6$ at the trivial character. Lemma~\ref{lem:crit} applies with $c=6$ and
$|A|=32$, and $u=96$ as before.
\end{proof}

Theorems~\ref{thm:square} and~\ref{thm:paired} together prove Theorem~\ref{thm:main}. The proofs leave many free choices
(of labels, heads and pairs), and we have not looked at equivalence of the resulting sets.

\section{The stored sets and the computer checks}\label{sec:checks}

The folder \texttt{anc/} holds one set for each group. Each file (\texttt{.csv}, one line) has $4608$ bytes in hexadecimal. Bits are read
from the least significant end of each byte; bit $i$, for $0\le i<36864$, is $1$ if the element with row-major index $i$
is in $D$, in the coordinates of the invariant factors, last coordinate fastest. The last coordinate, modulo
$144$, stands for $(x\bmod9,x\bmod16)\in C_9\times C_{16}$ if it equals $x$. The digests below are of the files
as stored, that is, of the hexadecimal text with its final newline.

\begin{center}\small
\begin{tabular}{lll}
\toprule
file & invariant factors & first 32 digits of the SHA-256 of the file\\
\midrule
\texttt{set-16-144.csv} & $[2,2,2,2,16,144]$ & \texttt{1e489ceaae89b44b8b73f421216417c3}\\
\texttt{set-8-144.csv} & $[2,2,2,2,2,8,144]$ & \texttt{4877c08104f5d5dc2617e53569ef5a34}\\
\texttt{set-4-16-144.csv} & $[2,2,4,16,144]$ & \texttt{5638ac82821b850c00bd803ee3037f05}\\
\texttt{set-4-8-144.csv} & $[2,2,2,4,8,144]$ & \texttt{a18091d85b9e113920b0e9a1dab4def1}\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Exact counts.} Two AI systems wrote separate programs that count differences in integers, two programs by one
system and one by the other. None imports another or a program that builds the sets. All three accept all four files.
\begin{itemize}
\item The OpenAI lane that found the sets enumerates all $18336^2=336208896$ ordered pairs of members and counts
each difference. A second program of that lane counts $|D\cap(D+g)|$ for all $36864$ elements $g$.
\item A checker by Anthropic's Claude, written from the definition of a difference set and the file format, also counts all
$18336^2$ ordered differences.
\end{itemize}
All three find the count $18336$ at $0$ and $9120$ at each of the $36863$ nonzero elements. The Claude checker rejects the first set
after one member is exchanged for a non-member; $22927$ nonzero elements then have a wrong count.

\noindent\textbf{Programs in} \texttt{anc/}. These were written by Claude for this paper and use only the Python standard
library.
\begin{itemize}
\item \texttt{check\_sets.py} needs only the files. It forms every translate $D+g$ as a bit string, counts
$|D\cap(D+g)|$ exactly, and includes the negative control just described.
\item \texttt{check\_structure.py} compares the files with the proofs. It rebuilds the layout of
Proposition~\ref{prop:layout}, reads the label and the sign of every cell from the file, and confirms that every label carries
packets as in Lemmas~\ref{lem:V}, \ref{lem:P} and~\ref{lem:pair}. For every label $\mu$ it also computes $X_\mu X_\mu^{(-1)}$, where $X^{(-1)}$ is $X$ with
all group elements negated, folded along $A$ by $\mu$, in integers. The result is $9$ (or $36$) at the zero cell and $0$
elsewhere, which is condition (2) of Lemma~\ref{lem:crit}.
\item \texttt{build\_sets.py} builds a set for each group with the label assignments written in the proofs of
Theorems~\ref{thm:square} and~\ref{thm:paired}, and applies the exact count to it. All four pass.
\end{itemize}
The stored files for the two groups with a factor $C_4$ make other choices than the proof of
Theorem~\ref{thm:paired}: their pairs are grouped differently, and for $C_{16}^2\times C_4\times C_2^2$ the labels with
$\eps_0\ne\eps_1$ are split $3+1$ in place of $2+2$. They satisfy the same lemmas, which is what
\texttt{check\_structure.py} tests. The exact counts do not depend on any of this.

\section{What is not shown}\label{sec:not}

\noindent\textbf{Smaller groups and other groups.} The order $|H|=2^{12}$ is not the least possible. Version 2.8 of the
project's record~\cite{Rec28}, public on 22 December 2026, lists $(9216,4560,2256)$ difference sets in
$C_9\times C_{16}\times C_8\times C_2^3$ and $C_9\times C_{16}\times C_8\times C_4\times C_2$, so $|H|=2^{10}$ and $a=5$. They come from a
further construction by OpenAI lanes of the same project and were counted exactly by a Claude program. They are not proved or
used in this paper. For $|H|=2^8$ we know of no set, and of no proof that covers all groups of that order. (For $|H|\le2^6$ there is none, by
\cite[Corollary 1.4]{FLSS2014}, which covers Hadamard difference sets with $k-\lambda\le529$.) Gordon's table~\cite{GordonTable}, at both commits (15 and 22 December 2026), lists as open $13$, $29$ and $58$ groups
$C_9\times H$ with $|H|=2^8$, $2^{10}$, $2^{12}$ for the Hadamard parameters. This paper gives sets for four of
the last $58$ and decides none of the others. The record~\cite{Rec28} lists sets for seven more of the $58$ and for two of the
$29$, and lists the earlier exclusions, first public in versions 1.0 to 1.3 of the record (7 December 2026), for $3$, $4$ and $5$ of the
$13$, $29$ and $58$. This leaves $10$, $23$ and $42$ groups that neither table decides. These counts are as of version 2.8; versions
2.9~\cite{Rec29} and 3.0~\cite{Rec30} add no set and no exclusion for $C_9\times H$ with $|H|\le2^{12}$.

\noindent\textbf{Partial results.} The notes of the lane that found the sets contain three further arguments. They were
written by the OpenAI system and have not been checked by a second system. We did not check their proofs, and nothing in this
paper depends on them. They exclude no group from having a
Hadamard difference set.
\begin{itemize}
\item \emph{A count for the packet shapes of Gu's set.} Suppose $|H|=2^{2a}$, $|A|=2^{a+1}$, and each label carries one packet of one of
the three shapes in Gu's set. Counting cells of each type gives a lower bound for the number of
quadratic packets, one of the three shapes, and the label condition gives an upper bound. The notes find at least $54$ against
at most $48$ for $a=5$, at least $102$ against at most $96$ for $a=6$, and no balanced solution for $a=4$. For $a=7$ the
bounds are $198$ and $224$, and Gu's set has $198$. This concerns layouts with those shapes only.
\item \emph{The range of the shapes used here.} The notes argue that if every label carries exactly one packet as in
Section~\ref{sec:square}, with $|H|=2^{2a}$, $|A|=2^a$ and one pulse per cell, then $a\ge6$, and that for $a=6$ the group $H$ is one of the two
groups of Theorem~\ref{thm:square}. Theorem~\ref{thm:paired} is outside this model, since its labels carry several packets. Other shapes
and groupings are not covered. The sets with $a=5$ in~\cite{Rec28} use a third shape and are consistent with this.
\item \emph{A necessary condition.} For any Hadamard difference set in $C_9\times H$, $|H|=2^{2a}$, and any
nontrivial character $\chi$ of $H$, the notes derive, with the methods of~\cite[Sections 4 and 5]{FLSS2014}, that the nonzero coefficients of the
nine numbers $\chi(D_j)/2^{a-1}$ (where $D_j$ is the part of $D$ over $j\in C_9$) in the standard integral basis have absolute values $3$; or $1,2,2$; or
$1,1,1,1,1,2$; or nine ones. It is a condition on projections. How it combines over all characters is left open in the notes.
\end{itemize}

\section{Credit}\label{sec:credit}

\begin{itemize}
\item The question is Question 6.8 of Feng, Leung, Schmidt and Smith~\cite{FLSS2014} (2014).
\item The first example with Sylow $3$-subgroup $C_9$ that we know of, the first answer to that question, and the
counterexample to Lander's conjecture~\cite{Lander1983} are due to Gu~\cite{Gu2026} and FireflySentinel~\cite{Firefly2026}, both public on 14
December 2026. The construction here starts from the method of that record, signed characters on the cosets of an elementary abelian
subgroup.
\item That ingredient is classical: see McFarland~\cite{McFarland1973} (1973), known to us through Applebaum et
al.~\cite[Theorem~1.8 and Section~2]{ApplebaumEtAl2023}, who credit the proof with characters to Dillon and describe the relation to the
covering extended building sets of Davis and Jedwab~\cite{DavisJedwab1997}.
\item The family of parameters is named after Menon; see~\cite{Menon1962}. Character sums as a tool for difference sets go back to Turyn~\cite{Turyn1965}. The product
construction is due to Menon~\cite{Menon1962} (1962), as recalled and proved by Turyn~\cite[Lemma~4]{Turyn1965}; see also Applebaum et
al.~\cite[Theorem~1.2]{ApplebaumEtAl2023}, who credit Dillon~\cite{Dillon1985} (1985) for the more general product of two subgroups.
Proposition~\ref{prop:ext} is the two-block case of the construction of Davis and Jedwab~\cite{DavisJedwab1997}, as cited in our notes; we did
not directly read their Theorem~2.4, and the proof here is self-contained. The papers of McFarland, Menon and Dillon were not opened either.
\item The four groups are open in Gordon's table~\cite{GordonTable} at commit 83606cd (15 December 2026) and still open at commit 38b9994 (22 December 2026). The four sets were first
made public in version 2.7 of the project's record~\cite{Rec27} on 22 December 2026, as rows of a table of candidate corrections, without
proofs. This paper gives the construction and the proofs. A search on
22 December 2026 by a separate Claude lane, through Gordon's table and its history, Gu's record, arXiv and the public repositories known to the project, located no earlier
statement of a difference set in these four groups. That search did not cover everything; if an earlier source exists, it is first.
\end{itemize}

\section{AI tools and provenance}\label{sec:ai}

This paper was produced by AI systems. Human understanding: none. A.~J. Johnson directed the project and has not checked the
mathematics or the programs; nor has any other person.
\begin{itemize}
\item \emph{Construction.} An OpenAI agent (lane ASTRA-Q68, requested as GPT 6.3 Astra; the session itself reported only the GPT-6 family) found
the two packets, the layout and the lifts, wrote the builders of the stored sets and its two counting programs, and wrote the notes
quoted in Section~\ref{sec:not}. It used a numerical search to find the grouping of the two copies in Section~\ref{sec:paired}. No result here
depends on a search being complete.
\item \emph{Check.} Anthropic's Claude Opus wrote the separate counting program of Section~\ref{sec:checks} and ran it on the four files, and in another lane searched for
earlier sources. A third lane found the use of Proposition~\ref{prop:ext}.
\item \emph{Paper.} Claude Opus wrote this text and the programs in \texttt{anc/}. The proofs of Proposition~\ref{prop:layout} and
Theorem~\ref{thm:paired} given here were written out by Claude from the lane's description of the layout and from its lists of pairs.
\end{itemize}
A separate Claude session that was given only this text read the proofs of Sections~\ref{sec:crit} to~\ref{sec:paired}, found no
gap (Proposition~\ref{prop:ext} was added later and was not part of that reading), and built a set in each of the four groups from the text with its own program; exact counts accepted all four. Its
remarks on the wording were applied. A later referee session of Anthropic's Claude Fable 5.2 read all proofs of
version 1.0, including Proposition~\ref{prop:ext}, rebuilt two of the four sets from the text and found no gap. An OpenAI GPT referee (requested
configuration GPT 6.2 Sol, high reasoning effort) read all proofs of version 1.1 on 24 December 2026, reconstructed the layout, independently
counted all shifts of the four stored sets with exact finite-field arithmetic, ran the three package programs and examined the records and earlier
sources, with the limitations noted in its report. It asked for small fixes and reported no error that changes a statement or a construction.
Versions 1.1 to 1.3, edited by Claude sessions, change no statement or proof. They correct what is said about other groups, date what is said about
Gordon's table, cite the project's records and add the credit to earlier work that the referees asked for. The lane notes are in a project repository that is not public. The four files and the programs in \texttt{anc/}
are enough to repeat the check of the sets.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}